\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Perf}{\operatorname{Perf}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Fuk}{\operatorname{Fuk}}
\newcommand{\bH}{\mathbb H}
\newcommand{\QH}{\operatorname{QH}}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\CO}{\operatorname{CO}}
\newcommand{\Dsg}{\mathrm D_{\rm sg}}
\newcommand{\ptcat}{\mathcal V}
\newcommand{\qgr}{\Gr_{\bH}}
\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\U}{\mathrm U}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\OC}{\operatorname{OC}}
\newcommand{\End}{\operatorname{End}}
\hypersetup{pdftitle={Regular polygons in Grassmannian mirrors},pdfauthor={Christopher D. Long}}
\title{Regular polygons in Grassmannian mirrors}
\author{Christopher D. Long}
\date{15 December 2026\\[3pt]{\small Revised 17 December 2026}}
\begin{document}
\maketitle
\begin{abstract}
For every odd prime $p$ we give an abstract split-closed two-periodic mirror equivalence at zero for the monotone Grassmannian $\Gr(2p,4p)$. The quaternionic real form accounts for all but four characters. We realize the remaining four on a single embedded $\U(p)^4$. A matrix cross-ratio reduces its minimal disks through a point to six projective families. We obtain four nonzero mutually orthogonal local systems without determining any of the six orientation signs. The annulus identity forces each residual Floer algebra to be a matrix superalgebra. The proof uses only the one-input disk differential on the new Lagrangian.
\end{abstract}

\section{Statement}
Let $p$ be an odd prime, $X=\Gr(2p,4p)$ with line area one, and $(Y,W)$ the Marsh--Rietsch mirror at $q=1$. We use complex coefficients, spin structures with zero background, rank-one complex local systems and the monotone Fukaya category in the sense of \cite[Section 2, especially Remark 2.2]{She}. We take the orientation double cover for the grading, so that degrees in the category are parities. The notation $D^\pi$ includes the triangulated envelope and idempotent completion. Write $\ptcat=\Perf_{\ZZ/2}(\C)$ and $\Dsg(Z)=D^b\operatorname{Coh}(Z)/\Perf(Z)$ with its hypersurface periodicity in the case below.

\begin{theorem}\label{main}
Let $Q=\qgr(p,2p)$ with trivial local system. For each fixed spin structure on the Lagrangian $L_p$ of Section~\ref{square}, exactly four rank-one complex local systems on $L_p$ have nonzero self-Floer cohomology. Together with $Q$ these objects split-generate the curvature-zero category. There are $\C$-linear triangulated equivalences
\[
 D^\pi\Fuk_0(X)\simeq \ptcat^{\oplus(\binom{2p}{p}+4)}
 \simeq \Dsg(W^{-1}(0))^\pi .
\]
The four systems detect the four unions of two nonopposite regular $p$-gons, one apiece. Their individual endomorphism algebras are isomorphic as superalgebras to $\End_\C(\C^{s|s})$ with $s=2^{2p-1}$.
\end{theorem}

For $\Gr(6,12)$ there are twenty paired characters and four more. Each of the latter gives one simple object up to shift, even though the corresponding local system has Floer rank $4096$. We do not prescribe which holonomy corresponds to which polygon pair. The equivalence is abstract, with a choice of parity on each simple. We make no assertion about other fibres, the coherent-sheaf direction of mirror symmetry or nonmonotone deformations.

\paragraph{Context.}
Castronovo \cite{Cas} treats Grassmannian torus generators, and Nohara--Ueda \cite{NUdisc} compute non-torus Floer groups in small examples. Their Example 3.3 gives the scalar six-term pattern. Here the Lagrangian has minimal Maslov number $2p$, so the Laurent polynomial occurs in a higher Maslov degree of the differential and the curvature is zero. For quaternionic nonvanishing see \cite[Proposition 17]{AACS}. We include the specific support calculation from \cite{Long} for independence. Our support argument uses the same local-coefficient observation as \cite[proof of Proposition 3.9]{JS}. Moore--Segal \cite[Theorem 2]{MS} give the ungraded semisimple Cardy theorem and explicitly flag the grading issue. We prove the needed graded statement from Sheridan's monotone annulus identity. The superdimension here is zero, so testing the annulus only on the unit would be insufficient. We never assume a comparison of product orientations on configurations with two free boundary inputs.

\section{Which characters have to be found?}\label{support}
The spectrum of $\QH(\Gr(r,s))$ consists of $r$-subsets $I$ of the roots of $t^s=(-1)^{r-1}$. In this description $c_j=c_j(U^*)$, for the tautological bundle $U$, evaluates as the elementary symmetric function $e_j(I)$, and $c_1(TX)$ as $s\sum_{z\in I}z$ \cite[Section 3]{Karp}, \cite[Proposition 1.12]{Cas}, \cite[Proposition 9.2]{MR}. A union of regular $p$-gons has root polynomial in $t^p$.

For clarity, the complete symmetric function relations at $q=1$ in our case say that $t^{2p}-e_1t^{2p-1}+\cdots+e_{2p}$ divides $t^{4p}+1$. Each subset gives a distinct evaluation. Their number equals the Schubert rank, so the algebra is reduced. Denote the summand where $c_1(TX)$ acts by zero by $R$.

\begin{lemma}\label{four}
In $\Gr(2p,4p)$ exactly $\binom{2p}{p}+4$ characters have value zero. In addition to the antipodally paired subsets, the four others have polynomials
\[
       (t^p-a)(t^p-b),\qquad a^4=b^4=-1,\quad a\ne b,\quad b\ne-a .
\]
Their $c_p$ values are $\sqrt2,-\sqrt2,\mathrm i\sqrt2,-\mathrm i\sqrt2$, each occurring once. The paired characters all have $c_p=0$.
\end{lemma}
\begin{proof}
First rotate the roots to $\mu_{4p}$. They have the unique form $\pm\mathrm i^j\eta$ with $j=0,1$, $\eta\in\mu_p$. In a zero sum the signed multiplicities yield separate relations in the two rows, by $[\mathbb Q(\zeta_p,\mathrm i):\mathbb Q(\zeta_p)]=2$. In each row the signed multiplicities are constant by the prime cyclotomic polynomial. A zero row of signed multiplicities consists of complete pairs and omissions. A nonzero row selects precisely one full $p$-gon. Since the total size is $2p$ and $p$ is odd, either both rows are paired or both select polygons. The latter choice gives four possibilities. Undoing the rotation gives the displayed polynomials. Their middle coefficient is $-(a+b)$, hence $e_p=a+b$. The paired polynomials are even.
\end{proof}

For $p=3$ put $\rho=\exp(\pi\mathrm i/12)$, $\xi=\exp(2\pi\mathrm i/12)$ and $C_j=\{\rho\xi^{j+4l}:0\le l<3\}$. Then $C_j^3$ has the common value $a_j=\exp((2j+1)\pi\mathrm i/4)$. The missing subsets are as follows.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Subset & $c_3$ & $c_6$\\
\midrule
$C_0\cup C_1$ & $\mathrm i\sqrt2$ & $-1$\\
$C_1\cup C_2$ & $-\sqrt2$ & $1$\\
$C_2\cup C_3$ & $-\mathrm i\sqrt2$ & $-1$\\
$C_3\cup C_0$ & $\sqrt2$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Thus $c_3$ alone distinguishes all four and separates them from the twenty paired characters. In general the missing idempotent within the zero summand is $c_p^4/4$, with products taken in quantum cohomology.

\section{An explicit submanifold}\label{square}
Write the ambient vector space as four ordered blocks $\C^p$. For $A,B,C,D\in\U(p)$ let $L_p$ be the set of column spaces of the isometries
\[
 F(A,B,C,D)=\frac1{\sqrt8}
 \begin{pmatrix}
 \sqrt3 I&I\\
 \sqrt3 A&-A\\
 B&\sqrt3 C\\
 DB&-\sqrt3 DC
 \end{pmatrix}.
\]
Denote the image at the identity by $x$. Simultaneous conjugation on the four variables comes from the diagonal action on the ambient blocks.

\begin{proposition}\label{geom}
This is a smooth embedded Lagrangian $\U(p)^4$ with trivial restricted tautological bundle. It is disjoint from the quaternionic Lagrangian when the quaternionic structure on $\C^{4p}$ preserves the first two and the last two blocks separately and $p$ is odd.
\end{proposition}
\begin{proof}
Direct multiplication gives $F^*F=I$. The compression of the plane projector to the first two blocks has eigenvalues $3/4,1/4$, each of multiplicity $p$. Its upper eigenspace is the graph of $A$. The analogous compression to the last two blocks has lower eigenspace the graph of $D$. The first compression is invertible, so the plane is the graph of a map between the two block pairs. In normalized graph coordinates $(I,\pm A)/\sqrt2$ and $(I,\pm D)/\sqrt2$ this map is $\diag(B/\sqrt3,\sqrt3 C)$. These formulas give a smooth inverse on the image.

The Stiefel connection form $\tr(F^*dF)$ is
\[
 \tfrac12\tr(A^*dA)+\tfrac14\tr(B^*dB)
 +\tfrac34\tr(C^*dC)+\tfrac12\tr(D^*dD).
\]
Each term is closed. The curvature is a nonzero scalar multiple of the pulled back Kähler form and $\dim_\mathbb R L_p=4p^2=\dim_\C X$. The frame trivializes $U$. For a quaternionic plane the first compression commutes with an antiunitary of square $-1$, hence its eigenspaces have even complex dimension. This is impossible here.
\end{proof}

Choose the quaternionic structure as in the proposition. The frame and the Lie group coordinates also exhibit orientability and spin. Any spin structure will do.

\subsection{Index and homology}
For $p=1$ the graph coordinates give a torus. Here are details establishing the required scalar index directly. The relative group $H_2(\Gr(2,4),L_1)$ is an extension of $\ZZ^4$ by the line class, by isotropy. For each of the four positive coordinate loops use a disk varying the corresponding matrix entry (now a scalar) over the unit disk, keeping the others one. The column formula is holomorphic of full rank on each disk. The first two rows suffice except when varying $A$ at zero, where the last two suffice. The connection integral gives their areas $1/2,1/4,3/4,1/2$ respectively.

To compute the Maslov index, in the graph chart $12\to34$ use scalar coordinates $a,b,c,d$ on the complexified parameter torus. The entries in row order, up to a common constant, are
\[
  b+3c,\quad (b-3c)/a,\quad d(b-3c),\quad d(b+3c)/a .
\]
The determinant of their four angular derivatives is a nonzero constant times $b c d^2 (b-3c)(b+3c)/a^2$ (equivalently compute the ordinary Jacobian and multiply by $abcd$). In the disk frame for $\det TX=(\det U^*)^4$ one must also multiply by the fourth power of the top minor, proportional to $a^4$. Indeed a graph-normalized frame multiplied by its top block gives the displayed column frame, and the quotient frame changes by the inverse determinant in the ambient volume. Thus the boundary determinant in an extending trivialization is proportional to
\[
 a^2 b c d^2 (b^2-9c^2).
\]
The last factor has the winding of $c^2$. Twice the determinant winding gives $4,2,6,4$. On a line it is $8$. Consequently area equals Maslov index divided by eight for the scalar pair.
On diagonal matrices the plane splits into a direct sum of $p$ scalar planes. Let $\iota_i$ vary the $i$th scalar plane only, leaving all others at the identity. This is a map of pairs from $(\Gr(2,4),L_1)$ to $(X,L_p)$.
\begin{lemma}\label{index}
Each $\iota_i$ induces an isomorphism on relative $H_2$ preserving area and multiplying the Maslov index by $p$. Hence $L_p$ is monotone with minimal Maslov number $2p$.
\end{lemma}
\begin{proof}
On ambient $H_2$ a line maps to a line. On boundary $H_1$ the map is an isomorphism by the determinants. In both pairs the map from absolute $H_2$ of the Lagrangian to ambient $H_2$ is zero by isotropy and the ambient rank one. The exact sequences give the assertion on relative homology. The maps agree there by conjugation with permutation matrices through the connected diagonal unitary group fixing $x$.

The simultaneous diagonal disk in all $p$ slots represents $p$ times a one-slot class. Indeed it factors through the product of the scalar pairs, where relative $\pi_2$ is the product of the relative groups. The direct sum map and relative Hurewicz then add the one-slot classes. Its complex tangent bundle pair is the scalar pair tensored over $\mathbb R$ with the real space of Hermitian $p$ by $p$ matrices. Indeed at scalar matrices the four infinitesimal variations are the four scalar tangent vectors multiplied independently by arbitrary Hermitian matrices. The complexification is all matrices. Thus its Maslov index is $p^2$ times the scalar index. Dividing by $p$ gives the claim. Scalar disks represent the relevant relative generators since the ambient space is simply connected and the scalar torus has abelian fundamental group. Areas agree by the line normalization. The common proportionality for the large pair is therefore $1/(8p)$.
\end{proof}

\section{A direct classification of the minimal disks}\label{direct}
Use the standard complex structure and take the boundary output to be the identity plane $x$ at $1\in\partial\mathbb D$.

\begin{proposition}\label{directprop}
Every Maslov-$2p$ holomorphic disk through $x$ is the orthogonal direct sum of a scalar Maslov-two disk on one line in $\C^p$ and the constant scalar plane on its orthogonal complement. The based problem is regular. Modulo reparametrization its six families are copies of $\mathbb P^{p-1}$, one per scalar winding.
\end{proposition}

\textbf{Step 1. Complementary minors.}
For a disk let $d_{ij}$ be the vanishing number of the determinant of projection to ambient blocks $i,j$. No such determinant vanishes on the boundary. In the given frame the cross determinants reduce, up to unitary factors and nonzero constants, to $\det(3C\pm B)$, homotopic through nonzero values to $\det(3C)$. If $\alpha,\beta,\gamma,\delta$ are the determinant windings of $A,B,C,D$, the argument principle gives
\[
\begin{array}{lll}
d_{12}=m+\alpha,& d_{13}=m+\gamma,& d_{14}=m+\gamma+\delta,\\
d_{34}=m+\beta+\gamma+\delta,& d_{24}=m+\alpha+\gamma+\delta,& d_{23}=m+\alpha+\gamma .
\end{array}
\]
If $F_{\rm ext}=F M$ on the boundary for a holomorphic disk frame $F_{\rm ext}$, then $m=\operatorname{wind}\det M$. The trace connection in Section~\ref{square} gives
\[
 4\,\mathrm{area}=4m+2\alpha+\beta+3\gamma+2\delta
 =d_{12}+d_{34}+d_{13}+d_{24}
 =d_{12}+d_{34}+d_{14}+d_{23}.
\]
One can also verify the normalization by checking a line and the scalar coordinate loops. For a minimal disk the common value is one. Thus either one of $12,34$ has a simple zero and the other five have none, or each cross pair $\{13,24\}$ and $\{14,23\}$ has exactly one simple zero and $12,34$ have none. These are six patterns. Solving the displayed linear system gives the monomials $1/c,b,1/(ab),c/d,ac,d/b$ in the holonomies on the four determinant loops, in some order. Here lower-case letters denote the holonomies in upper-case order. In particular a complementary pair of invertible projections exists throughout the closed disk. To recover the windings, subtracting $d_{13}$ from $d_{23},d_{14}$ gives $\alpha,\delta$ respectively. Now $d_{12}$ gives $m$, and $d_{13},d_{34}$ give $\gamma,\beta$. The count here uses only nonnegativity of holomorphic zero multiplicities. It requires no transversality assumption.

\textbf{Step 2. A holomorphic matrix cross-ratio.}
When $d_{12}=d_{34}=0$ take the graph $G$ from blocks $1,2$ to $3,4$. Otherwise use the graph from $1,3$ to $2,4$. Both $G$ and $G^{-1}$ are holomorphic on the disk and smooth to the boundary. Write
\[
           G=\begin{pmatrix}u&v\\w&r\end{pmatrix},\qquad
           G^{-1}=\begin{pmatrix}e&f\\g&h\end{pmatrix}.
\]
Associate to the two source and two target blocks respectively
\[
             H_1=eu,\quad H_2=hr,\quad H_3=ue,\quad H_4=rh ,
\]
indexing by graph order. Each block of $G$ intertwines the corresponding matrices. For instance $uev=vhr$ follows from $ue+vf=I$ and $fv+hr=I$.

On the boundary the original graph is
\[
 \frac1{2\sqrt3}\begin{pmatrix}C&0\\0&DC\end{pmatrix}
 \begin{pmatrix}T+3I&T-3I\\ T-3I&T+3I\end{pmatrix}
 \begin{pmatrix}I&0\\0&A^{-1}\end{pmatrix},\qquad T=C^{-1}B.
\]
Absorb the two outer unitary factors into the ambient blocks and diagonalize $T$ simultaneously in the four blocks. Thus pointwise it is a direct sum of scalar graphs. Under block unitary changes the four $H_j$ transform by unitary conjugation in their respective blocks. Each $H_j$ is normal with the same eigenvalues
\[
        F(t)=\frac{(t+3)^2}{12t},\qquad t\in\operatorname{Spec}(T).
\]
The circle maps bijectively to an ellipse centered at $1/2$ with semiaxes $5/6,2/3$, enclosing $0,1$. For the switched graph the scalar expression changes to $F/(F-1)$, by solving the first graph equation for the second source coordinate. The new curve encloses $1$ and excludes $0$, since the transformation sends the old exterior to the new interior. Denote the bounded domain in either case by $\Omega$.

The determinant of $H_1$ has numerator the product of the two minors from replacing the first source by the first target, and conversely, with denominator the product of the graph minors. For $I-H_1=f w$ use the other two minors. This follows immediately by projecting the graph in each direction. More precisely, for source $i,j$ and target $k,l$ in order the zeros of $\det H_1$ have total number $d_{jk}+d_{il}$, those of $\det(I-H_1)$ have number $d_{jl}+d_{ik}$, with the order within a subscript ignored. The same formulas hold for the remaining $H_j$ by block inversion or boundary equality of characteristic polynomials. Hence $\det(H_j-I)$ has exactly one simple zero in both cases. In the switched case the numerator uses $12,34$.

\textbf{Step 3. Rank one.}
For any $a$ in the exterior of the curve, $\det(H_j-aI)$ has zero winding by continuation to infinity. Thus the spectrum lies in $\overline\Omega$ everywhere. Choose a conformal map $\psi:\Omega\to\mathbb D$ taking $1$ to zero and the common output eigenvalue to $1$. It and its inverse extend holomorphically across the analytic Jordan boundaries by reflection. Holomorphic functional calculus gives
\[
                     M_j=\psi(H_j).
\]
These matrices are holomorphic, unitary on the boundary, equal to $I$ at the output, and their determinants have the same single simple zero. Indeed $\psi(z)/(z-1)$ is an invertible holomorphic factor on the closed domain.

The characteristic polynomials are the same throughout the disk by boundary equality, so the zero position agrees for all four matrices. Any such matrix has the form $I-P+bP$ for an orthogonal rank-one projector $P$ and the scalar degree-one Blaschke factor $b$ with that zero and $b(1)=1$. Take $P$ onto the kernel at the zero and divide on the right by $I-P+bP$. The result extends holomorphically and invertibly, and it and its inverse are contractions by the boundary maximum principle. It is therefore constant unitary and equals $I$ at the output.

Each graph block intertwines the resulting projectors, by cancellation of $b-1$. At the output all four entries are nonzero scalar matrices. Consequently the four projectors coincide. The graph splits holomorphically on the common line and its orthogonal complement. On the boundary this is a splitting of Lagrangian data as well, by the smooth inverse in Proposition~\ref{geom}, or by equivariance under the phase rotation of this line. The line component is nonconstant by its cross-ratio, hence has area at least $1/4$. Area adds under direct sum by the determinant bundle. The complement is constant.

\textbf{Step 4. Scalar uniqueness and existence.}
Normalize $b(z)=z$ by reparametrization. Then the scalar cross-ratio is fixed, namely $H=\psi^{-1}(z)$. Its boundary values determine $t$ uniquely. The four graph entries have prescribed positive boundary moduli from the scalar graph in Step 2, also after switching. Their zeros are determined by Step 1 since each entry is a minor divided by a graph minor. Their locations are fixed by $H$ and $H-1$, using $H=ur/(ur-vw)$. This gives uniqueness by the maximum principle for quotients and the fixed output.

For existence, prescribe those zeros and moduli for each scalar entry, solving the harmonic Dirichlet problem for the log modulus and multiplying by the required Blaschke factors. Fix phases at the output. The quotient $ur/(vw)$ agrees with $H/(H-1)$, since the divisors, boundary moduli and output values agree. Then $ur-vw$ never vanishes, by the simple zero assignments and this quotient. The phases relative to the model graph are row and column phases since their cross-ratio is one. To see invariance explicitly, phases $\lambda_i$ on the original four ambient coordinates send $(A,B,C,D)$ to
\[
 ((\lambda_2/\lambda_1)A,(\lambda_3/\lambda_1)B,
   (\lambda_3/\lambda_1)C,(\lambda_4/\lambda_3)D).
\]
This follows by renormalizing the first row of the frame. It works for either ordering of the graph. In the original graph $H$ and $H-1$ each have one zero, in distinct locations. In the switched graph only $H-1$ has a zero. Thus the prescribed divisors exist in every pattern, and the minor formula fixes the area at $1/4$.

\textbf{Step 5. Regularity.}
Consider a holomorphic infinitesimal variation with Lagrangian boundary values and zero variation at the output. The induced variations of $M_j$ are tangent to the unitary group on the circle. At $M=\diag(z,I)$ they have exactly the form
\[
                  \dot b P+(z-1)\dot P,
\]
where $\dot b$ varies a disk automorphism fixing $1$ and $\dot P$ varies an orthogonal line projector. Indeed the lower square block is skew-Hermitian on the boundary, hence constant and then zero. For the off-diagonal row $a$ and column $c$ the condition is $a=-z c^*$, so both are affine by Fourier expansion and vanish at $1$. The upper entry $d$ satisfies $d=-z^2\bar d$, giving exactly the two real automorphism parameters after fixing $1$.

For an intertwining block $g$ with $M_jg=gM_i$, differentiate in the variation and then in $z$ at the output. As $\dot g(1)=0$, $M_i(1)=M_j(1)=I$, and $g(1)$ is a nonzero scalar matrix, this gives
\[
 \dot b_j'(1)P+\dot P_j=\dot b_i'(1)P+\dot P_i.
\]
The off-diagonal parts identify the projector variations. The full functions $\dot b_i$ agree by differentiation of $\det M_i=\det M_j$: the determinant variation at $\diag(z,I)$ is the top variation because the lower square variation vanishes. Equality of characteristic polynomials differentiates even for infinitesimal solutions, since $eu,ue$ and $hr,rh$ have equal characteristic polynomials within each pair, and $I-eu=fw,\ I-rh=wf$ relate the two pairs. Thus the four variations come from one line variation and one automorphism variation. Subtract the corresponding actual line and domain variations. Now every $\dot H_j$ vanishes, so every graph variation is block diagonal on the line and its complement by intertwining. The complement has constant totally real boundary condition and fixed output, hence zero variation. On the scalar line $\dot H=0$ fixes $t$ on the boundary. Each simple entry zero stays fixed to first order by the product formulas for $H$ and $H-1$. Thus the logarithmic variations of all entries are holomorphic, purely imaginary on the boundary and zero at $1$, so vanish. In particular there is no assumption that a linearized solution integrates to a family. The based kernel modulo automorphisms has real dimension $2p-2$, equal to the index.

For precision, the parameterized real index is $\dim L_p+2p$ and fixing the output subtracts $\dim L_p$. The computed kernel before the two-dimensional reparametrization quotient thus proves surjectivity with the point constraint. Each disk is simple since its cross-ratio on the active line separates domain points. There are no automorphisms. The maps parametrized by the orthogonal projectors depend smoothly on them and give all kernel directions after normalization, so these compact families identify the moduli smoothly. No bubble tree through the output can contain two positive disks or any positive sphere, because their minimum areas are $1/4$ and $1$ respectively. With just the output there is no stable constant component. Consequently all these based counts persist under small generic perturbations of the almost complex structure and output. Indeed the universal implicit function theorem gives a local submersion at each point of this compact fibre. Any extra solutions for data tending to these data would have a subsequence converging into the same neighborhoods by Gromov compactness. This proves Proposition~\ref{directprop}.\hfill$\square$

\section{The first differential with undetermined signs}\label{pearl}
We detail how much of the oriented disk calculation is necessary. We use the spin pearl complex, its product and the PSS comparison \cite[Sections 4--5 and 7.3, Theorem 4.17]{Zap}, with cohomological indexing. See also \cite[Sections 2.3 and 5.1]{Smith}. Here $X$ is simply connected, both branes are closed and spin, and our Maslov minima exceed two. Each pearl for a self local system carries the product of the boundary holonomies of its disks, with all gradient line transports cancelling. We use positive boundary weighting, replacing all characters by their inverses under the opposite convention. This coefficient extension respects every gluing identity by multiplication of parallel transports. Fixed-index counts are finite by monotonicity. We only use generic data for the full complex.

\subsection{From based disks to the differential}
Write $N=2p$. On the first page the algebra is $H^*(L_p;\C)$ with its ordinary product, recording energy separately. The differential $d_j$ on page $j$ has ordinary degree $1-jN$ after suppressing the energy variable. The first positive differential on $H^{N-1}$ has values in $H^0$. Evaluating at the point $x$ amounts, up to the convention for the degree, to integrating the input over the boundary evaluation of the based disks, with the other boundary mark free.

Here are details of this last identification. In the homological pearl complex, take Poincar\'e duals. An input is a Morse cycle of dimension $\dim L_p-(N-1)$ and the output is the fundamental class. Use a Morse function with one maximum near $x$ and generic metric. The stable manifold of the maximum is that point. The index-$N$ part of the differential between these degrees consists of precisely one disk with its two ordered marks, the first incident to the input unstable chains and the second incident to the maximum. Indeed a positive pearl has at least one disk and every nonconstant disk costs at least $N$. Zero-energy trajectories are already incorporated in the Morse cycles. The coefficient of the maximum reads the fundamental class, since the manifold is oriented and the maximum unique.

Equivalently intersect the unstable cycle with the pushforward of the based family times its boundary circle. The two-mark domain over a fixed output is a circle cut at that output, traversed once. Its ends both evaluate at the maximum and miss the closed input chains. The unstable chains compactify by broken trajectories, whose codimension-one faces cancel on a Morse cycle. Strata of positive codimension can be avoided for this zero-dimensional intersection by general position. Thus the intersection pairs the ordinary cohomology class with the indicated evaluation cycle. This is the one-disk term of the pearl differential of \cite[Section 4.2.2]{Zap}. In particular no operation on a two-dimensional space of marked-point positions is involved. The Morse data may be chosen after the regular small perturbation above. The same argument transports the evaluation cycle back to the computed families, using the universal boundary circle and the absence of any positive splitting.

More precisely let $B$ denote the based moduli with its additional mark away from the output, let $\mathrm{ev}$ be the resulting evaluation and let $Z$ denote an oriented unstable chain. At an incidence point the orientation line is
\[
 \det T(B\times_L Z)=\det TB\otimes\det TZ\otimes(\det TL)^\vee ,
 \qquad L=L_p .
\]
This is the $k=1$ incidence determinant in \cite[Section 4.2.2]{Zap}: there are no intermediate flow constraints, the outgoing stable space is zero, and the incoming normal determinant is $\det TL\otimes(\det TZ)^\vee$. Parametrizing the two marks at $-1,1$ and dividing by the one-dimensional stabilizer gives the same domain as fixing $1$, freeing the other mark and dividing by the two-dimensional stabilizer of $1$. The change between quotient orientations is a fixed sign by transitivity on the free mark and connectedness of its parameter interval. After the spin trivialization the remaining disk orientation is continuous before imposing $Z$.

For signs, orient the constrained disk operator by the spin structure, the evaluation constraint by the orientation at the maximum, and the extra boundary parameter by the boundary orientation. The determinant line of the additional incidence constraint is obtained by adjoining the oriented unstable tangent space and removing the target tangent space in the evaluation exact sequence. This is precisely the oriented intersection construction. Reordering these factors, the translation parameter and the Morse orientation lines multiplies by a sign depending only on their dimensions. In particular that sign is common to all inputs of the given degree, with the same Morse orientation convention for their representing cycles. Alternatively the oriented free-mark family defines a single homology class before any input is chosen. The six remaining signs comparing the constrained disk orientations to complex projective orientations are constant separately on the connected families. We allow all six to vary independently.

\subsection{The evaluation cycles}
For unitary block $j$ let $b_{j,r}$ be the slant of $c_r$ of the universal clutched bundle over $S^1\times\U(p)$, pulled back to that block, $1\le r\le p$. Use compatible orientations so that the first class measures determinant winding. These are exterior generators. Indeed the classical cohomology of $\U(p)$ is exterior in degrees $1,3,\ldots,2p-1$. To check indecomposability of our classes restrict to the map
\[
 \mathbb P^{r-1}\times S^1\longrightarrow\U(p),
 \qquad (S,t)\longmapsto I-P_S+tP_S
\]
using a fixed $\C^r\subset\C^p$ and the orthogonal projector $P_S$. Every positive-degree class pulls back into the circle ideal because the slice $t=1$ is constant, so all decomposables pull back to zero. The following computation pairs $b_{j,r}$ with this cycle with value one.

On a based family the active line $S$ is tautological over $\mathbb P^{p-1}$, and the $j$th boundary matrix acts by a scalar loop of winding $v_j$ on $S$ and by one on its complement. This follows from the inverse graph coordinates and the fixed scalar representative after normalizing the Blaschke factor. With $h=c_1(S^*)$ and $\tau$ the oriented generator on the clutching and boundary circles, the total Chern class is
\[
 c(S^\perp)(1-h+v_j\tau)=1+\frac{v_j\tau}{1-h}.
\]
Thus integration over the two circles gives $v_jh^{r-1}$. This proves the generator claim by restriction and gives $v_j$ for the based count of $b_{j,p}$ in complex orientation.

Writing $u=(a,b,c,d)$ for the determinant holonomies, the first differential on the four degree-$2p-1$ generators therefore has vector of scalar coefficients
\[
 \sum_v \epsilon_v u^v v,\qquad \epsilon_v\in\{1,-1\},
\]
up to a fixed choice of bases. Its simultaneous vanishing is the critical condition in logarithmic coordinates. Make the unimodular substitution
\[
 x=c^{-1},\qquad y=(abc)^{-1},\qquad z=d^{-1},\qquad w=b^{-1}.
\]
The six monomials in the order $1/c,1/(ab),c/d,ac,d/b,b$ become the terms, without coefficients, of
\begin{equation}\label{P}
 P=A x+B y/x+C z/x+D w/y+E w/z+F/w .
\end{equation}
Here $A,\ldots,F$ denote scalar coefficients, independent of our earlier matrix notation.

\begin{lemma}\label{collapse}
A system has nonzero Floer cohomology precisely at a critical point of \eqref{P}. At such a point its parity dimensions are both $2^{4p-1}$.
\end{lemma}
\begin{proof}
The first differential vanishes on all lower generators by degree. If any generator maps to a nonzero multiple of the unit, the derivation rule makes the next page zero with invertible energy parameter. Otherwise the first differential vanishes and each later one vanishes by degree on every generator, hence on the algebra. To justify specialization directly, transfer the pearl differential to Morse cohomology by splitting off the contractible part of the Morse complex. A term with $j$ positive energy units has degree $1-jN$, even with the intervening degree $-1$ Morse homotopies. All transfer series terminate by bounded degree, since each added perturbation followed by a homotopy lowers degree by at least $N$. If earlier transferred differentials vanish the next coefficient is exactly the next page differential. In the collapse case the transferred complex thus has zero differential after specialization. In the acyclic case take the contraction for the first coefficient given by multiplication by a generator mapped to $1$. Its degree is $N-1$. Composing this contraction with any higher coefficient lowers degree strictly. The resulting perturbation of the contraction is again finite (invert the identity plus the degree-lowering error in the contraction equation). Thus acyclicity persists at energy parameter one. The ranks follow from the exterior algebra on $4p$ odd classes.
\end{proof}

\begin{lemma}\label{signs}
For any six nonzero complex coefficients, \eqref{P} has precisely four critical points if $BD=CE$, and eight otherwise. All are simple.
\end{lemma}
\begin{proof}
Put $Y_1=By$ and $Y_2=Cz$. On the torus the four critical equations are equivalent, also as ideals, to
\[
 xw=F/A,\qquad Y_1^2=BD\,F/A,\qquad Y_2^2=CE\,F/A,\qquad
 Ax^2=Y_1+Y_2 .
\]
Indeed the $y,z$ equations equate the two middle pairs of terms, and the $x,w$ equations then give $Ax=F/w$. For any of the four choices of the two square roots having nonzero sum there are two choices of $x$, and $w$ is forced. When the squares agree exactly two of the four choices have nonzero sum. Otherwise all four do. The equations are triangular with nonzero diagonal derivatives in the order $Y_1,Y_2,x,w$.
\end{proof}
In particular there are at least four nonzero systems for the actual, as yet undetermined signs. The simultaneous negation of $Y_1,Y_2$ and the two choices of $x$ give one orbit under $(x,y,z,w)\mapsto(\mathrm i x,-y,-z,-\mathrm i w)$.

\section{Orthogonality and simple algebras from the annulus}\label{annulus}
All arguments in this section use the ordinary curvature-zero monotone category. The closed algebra $R$ is a product of copies of $\C$ in even parity, with the restricted nondegenerate quantum pairing. The ambient complex dimension $n=4p^2$ is even. For a brane $K$ put $H_K=\HF^*(K,K)$, using the associative sign convention for the cohomological product. Write
\[
 f_K=\CO^0_K:R\to H_K,\qquad g_K=\OC^0_K:H_K\to R.
\]
The support of $K$ consists of the primitive idempotents $e$ with $f_K(e)\ne0$.

We recall the precise consequences of \cite[Section 2]{She} we use.
\begin{enumerate}
\item The maps $f_K$ are unital and central, and the length-zero maps factor through the given curvature summand (Proposition 2.9 and Corollary 2.11). Centrality follows by taking the one-input identity for a Hochschild cocycle on a closed morphism. The same identity identifies the left and right quantum actions on mixed morphisms.
\item For $\tau_K(u)=\langle g_K(u),1\rangle$ the pairing $\tau_K(uv)$ is perfect by Lemma 2.4. It is even since $n$ is even. Moreover, for $r\in R$,
\[
 \langle g_K(u),r\rangle=\tau_K(f_K(r)u).
\]
Indeed apply Proposition 2.2 to the length-zero chain $u$ and use the Frobenius property, as in Proposition 2.6. The cap product on this chain uses only the zero-input part of the cochain. All quantum inputs are even.
\item For an object $J$ in the same summand the annulus of Lemma 2.15, restricted to a length-zero chain on $K$, factors $f_Jg_K$ up to sign through
\[
 H_K\xrightarrow{\ \Delta_J\ }
 \HF^*(J,K)\otimes\HF^*(K,J)[n]
 \xrightarrow{\ \mathrm{composition}\ } H_J .
\]
Here the first arrow is the component $0|1|0$ of the bimodule coproduct, by Remark 2.9. No other Hochschild inputs are available. The last arrow is the binary product, in the composable order. In particular $\Delta_K$ is a bimodule map for the outer actions on cohomology: the one-side-input bimodule equations give this after passing to closed representatives. Thus if $u$ lies in a graded two-sided ideal $I\subset H_K$, then $f_Kg_K(u)\in I$. Indeed write $u=u1$ and act on $\Delta_K(1)$ on an outside factor before multiplying. If $\Delta_K(1)=\sum a_i\otimes b_i$ with homogeneous tensors, the result before composing has summands of the form $\pm(ua_i)\otimes b_i$ in the left module convention. Only the two-sided ideal property is used. Swapping the two output factors or introducing the graded signs does not change ideal membership.
\end{enumerate}
These assertions use uncurved operations in the given summand. The length-zero cycles here are ordinary Floer cycles included as Hochschild chains. The argument takes place for finite full subcategories, which suffice by adjoining any additional object under consideration.

\begin{lemma}\label{orth}
The image of $g_K$ is the sum of the fields in the support of $K$. Orthogonal objects have disjoint supports. When $K$ is nonzero and supported on just one field, $H_K$ has no proper nonzero graded two-sided ideal.
\end{lemma}
\begin{proof}
By the perfect pairing and adjunction, $\operatorname{im}g_K=(\ker f_K)^\perp$. The distinct field factors pair orthogonally, each with nonzero norm on its primitive idempotent. This gives the first assertion. When the mixed Floer groups vanish the factorization above gives $f_Jg_K=0$, proving the second assertion.

For the last assertion write $e$ for the unique support and choose a nonzero homogeneous $u$ in a graded ideal $I$. Choose $v$ of the same parity with $\tau_K(uv)\ne0$. Then
\[
 g_K(uv)=\frac{\tau_K(uv)}{\langle e,e\rangle}\,e.
\]
Thus $f_Kg_K(uv)$ is a nonzero multiple of $1_K$. It belongs to $I$ by the third property, proving the claim.
\end{proof}

\begin{lemma}\label{matrix}
If $K$ as in the last assertion has parity dimensions $2^{4p-1},2^{4p-1}$, then $H_K\cong\End_\C(\C^{s|s})$ with $s=2^{2p-1}$.
\end{lemma}
\begin{proof}
The ordinary Jacobson radical is invariant under the parity involution, hence graded. It is proper and so zero. By Artin--Wedderburn the algebra is an ordinary product of matrix algebras, and parity permutes the factors transitively since each orbit gives a graded ideal. There are one or two factors. In the latter case their dimensions agree, giving $2^{4p}=2d^2$ for an integer $d$, impossible by the valuation at two. In the former case parity on $M_{2^{2p}}(\C)$ is inner. Its implementing matrix squares to a scalar and can be rescaled to an involution. The two eigenspaces have equal size because the even dimension minus the odd dimension is the square of their dimension difference. This proves the assertion.
\end{proof}

\section{Generation and the equivalence}
\subsection{The quaternionic contribution}

In this subsection use general parameters $1\le k<m$, $X=\Gr(2k,2m)$ and $L=\qgr(k,m)$. Write $U$ for the tautological complex bundle on $X$, $c_j=c_j(U^*)$ and $i:L\hookrightarrow X$. Let
\[
 \Omega=\{z\in\C:z^{2m}=-1\},\qquad
 \mathcal P=\{I\subset\Omega:|I|=2k,\ I=-I\}.
\]
\begin{proposition}\label{quatsupport}
The length-zero closed--open homomorphism induces an isomorphism of unital algebras
\[
 \QH(X)/(c_1,c_3,\ldots,c_{2k-1})\ \xrightarrow{\ \sim\ }\ \HF^*(L,L).
\]
In particular $\HF^*(L,L)=\C^{\mathcal P}$ in even parity. The full split-closed subcategory generated by $L$ is equivalent to $\ptcat^{\oplus\binom{m}{k}}$.
\end{proposition}

\begin{proof}
An antiunitary $J$ on $\C^{2m}$ with $J^2=-1$ induces an anti-symplectic involution of $X$ whose fixed locus is $L$. The quaternionic Schubert cells have dimensions divisible by four, with one cell for each $k$-subset of an $m$-set. In particular $L$ is simply connected, has $\pi_2=0$ and is spin. The relative homology and homotopy sequences identify $H_2(X,L)$ with $H_2(X)$ and $\pi_2(X,L)$ with $\pi_2(X)$. The Maslov index of a sphere viewed as a relative class is twice its Chern number. Thus $L$ is monotone of minimal Maslov number $4m$, and has curvature zero.

The ordinary restriction $i^*:H^*(X)\to H^*(L)$ is onto. To see this, write $L=\operatorname{Sp}(m)/(\operatorname{Sp}(k)\times\operatorname{Sp}(m-k))$. The equal-rank cohomology presentation gives the polynomial algebra in the elementary symmetric functions in the squared roots of the two blocks, modulo positive-degree symmetric functions in all the squared roots. Indeed in the classifying-space fibration the invariant ring of the subgroup is finite free over that of the full group, so base change along the augmentation computes the fibre cohomology. For detail, the cohomology of $B\operatorname{Sp}(a)$ over $\C$ is the polynomial ring in the universal symplectic Chern classes in degrees $4,8,\ldots,4a$. On a maximal torus the corresponding complex bundle has weights $\pm t_j$, giving the asserted symmetric functions up to signs. The polynomial algebra in the $m$ squared roots is free over the full symmetric invariants by the symmetric polynomial basis theorem. Averaging over the block permutations makes their invariants a direct summand, so higher Tor vanishes in the fibre calculation. The classifying space of the full group is simply connected, hence the Eilenberg--Moore spectral sequence for this pullback converges, concentrated in Tor degree zero. The second block is eliminated by the total Chern class identity for the tautological bundle and its complement. The first block generators, up to signs, are $i^*c_{2j}$, while $i^*c_{2j-1}=0$ by symplectic self-duality.

Choose a perfect Morse function on $L$ with the quaternionic Schubert indices, for example the trace of a diagonal quaternionic Hermitian matrix with distinct generic real entries against the projection onto a plane. Critical planes are coordinate planes, and the Hessian in each off-diagonal quaternionic direction contributes zero or four to the index. All pearl generators are even, so the differential vanishes. In particular at the monotone specialization
\[
 \dim_\C\HF^*(L,L)=\binom{m}{k}.
\]
Use the degree calculation in \cite[Sections 2.3 and 5.1, Lemma 5.1]{Smith}. A positive-area term in the length-zero closed--open map on a class of degree $a$ has output degree $a-4m\ell$ with $\ell\ge1$. For $1\le j\le 2k$ the degree $2j$ of $c_j$ is strictly below $4m$. Hence $\CO^0_L(c_j)=i^*c_j$ in the perfect Morse model, and every odd-indexed Chern class maps to zero.

To check surjectivity it suffices to use these low-degree inputs. Filter the specialized Floer vector space by Morse degree at most $a$. The product preserves the increasing filtration in the sense $F_a F_b\subset F_{a+b}$, with cup product as leading part, since every positive-area contribution lowers the sum of degrees by a positive multiple of $4m$. For a homogeneous classical basis choose polynomials in the restrictions of the even-indexed Chern classes, homogeneous in cohomological degree. Their Floer evaluations have those basis elements as leading terms, so are linearly independent by descending degree. All evaluations lie in the image because the length-zero map is a unital algebra homomorphism \cite[Section 2]{She}. This proves surjectivity without needing a comparison on ambient input classes of degree at least $4m$.

The quotient by those odd-indexed classes is the function algebra on the subsets whose monic root polynomial is even. These are exactly the $\binom{m}{k}$ choices of $k$ antipodal pairs. Surjectivity and dimensions prove the claimed isomorphism.

In the split closure the primitive idempotents give summands $L_I$ with endomorphisms $\C$ in even parity and with zero graded morphisms between different summands. A strictly unital minimal model of these objects has only scalar identities and no higher operations. Thus their split-closed triangulated envelope is $\ptcat^{\oplus\binom{m}{k}}$.
\end{proof}
We return to $k=p,m=2p$. Thus $Q$ occupies all $\binom{2p}{p}$ paired fields of $R$.

\subsection{Orthogonality on the same underlying Lagrangian}
For two distinct systems $\rho,\rho'$ on $L_p$, the spin structure being fixed, we have
\[
 \HF^*((L_p,\rho),(L_p,\rho'))=0.
\]
We give the local-coefficient argument to clarify the extension from tori in \cite[proof of Proposition 3.9]{JS}. The zero-energy Morse differential for a small Hamiltonian push-off has coefficients in $\rho^\vee\otimes\rho'$. Indeed the two sides of a thin strip transport in opposite directions along the gradient line. All nonlocal terms carry a positive Maslov multiple of $N$ and lower ordinary cohomological degree relative to the Morse differential by that multiple. To see this, cap the short chords inside a Weinstein neighborhood and use the small graph isotopy to put both boundaries on $L_p$. The strip energy is the relative area plus an error bounded by the oscillation of the small Hamiltonian (up to the two short caps). A negative multiple of $1/4$ is excluded, and strips in the zero-area class stay in the neighborhood by the local energy bound for escaping strips. The local Floer--Morse comparison for a sufficiently small graph identifies this part with the Morse complex, or a chain equivalent local complex. This is the thin-strip argument for the Oh filtration \cite{Oh}. Parallel transport multiplies on every broken strip, so its use here requires no comparison of signs between positive classes.

As a space $\U(p)\cong S^1\times\operatorname{SU}(p)$ by splitting the determinant with $\diag(t,1,\ldots,1)$. The coefficient system has nontrivial holonomy $\lambda$ around at least one such circle. The cellular complex of that circle has differential $\lambda-1$ and is contractible. K\"unneth gives zero twisted cohomology for the product. The contraction of the Morse complex perturbs to a contraction of the whole complex as in Lemma~\ref{collapse}, since each positive term followed by the Morse contraction strictly lowers ordinary degree. This proves orthogonality for complex local systems, including nonunitary ones. Each system is also orthogonal to $Q$ by geometric disjointness.

\subsection{Counting supports}
Every nonzero brane has nonempty support by unitality. By Lemmas~\ref{collapse} and \ref{signs} there are at least four mutually orthogonal nonzero systems. By Lemma~\ref{orth} none can use a paired field and no two can share a field. Lemma~\ref{four} leaves exactly four fields. Consequently each of the systems occupies precisely one field, all four are occupied, and there are no more systems with nonzero Floer cohomology. In particular the actual six coefficients satisfy
\[
                         BD=CE.
\]
This necessity uses Floer theory. The first differential by itself allows eight solutions. The argument does not specify the remaining signs or choose holonomies in a particular spin convention.

For the full subcategory on $Q$ and these systems the product of the length-zero maps is injective on $R$. It factors through the full closed--open map to Hochschild cohomology of this subcategory, which is therefore injective. Sheridan's Corollary 2.18 \cite{She} gives split-generation.

\subsection{The two categories}
Lemma~\ref{matrix} applies to each of the four systems. In its endomorphism algebra split off the even projector to a single even line. Its corner consists only of scalars in parity zero, and all other diagonal matrix projectors give isomorphic objects or their shifts by the homogeneous matrix units. Hence it recovers the original object by taking shifts and sums. The quaternionic summands have the same scalar endomorphism property. The matrix argument uses the associative cohomology algebra only. We pass to the idempotent completion of the triangulated category, where a projector has a summand and its corner computes the graded endomorphisms of that summand. All the chosen simples are mutually orthogonal. In a strictly unital minimal model only scalar units remain, so all higher products vanish. This proves the first equivalence of Theorem~\ref{main}.

The critical scheme of $W$ is reduced by the Jacobi ring identification \cite[Proposition 9.2]{MR}. Its points correspond to the root subsets above \cite[Corollary 3.12]{Karp}. For the cyclic Fourier columns with exponents $0,\ldots,4p-1$ each term of the mirror potential replaces the last exponent of a consecutive minor by the next one. The Vandermonde quotient is the sum of the roots, with the cyclic reordering sign absorbed by $z^{4p}=-1$. Thus $W$ takes the value $4p\sum_{z\in I}z$. In particular exactly the predicted points occur on the zero fibre. A reduced isolated Jacobian point on a smooth variety has invertible Hessian, since the first derivatives generate the maximal ideal locally.

After idempotent completion the category is determined by their formal neighborhoods \cite[Theorem 2.10]{Orl}. The singularities are isolated. We can equivalently take the direct sum of the local completed matrix factorisation categories by \cite[Sections 4 and 5.4]{Dyc}, applied after separating the finitely many points. More explicitly, the completed singular neighbourhood is the disjoint union of the formal neighbourhoods of those points. Orlov's comparison applies to the fibre and to a disjoint union of affine quadrics with these same completions. Each scheme is separated, of finite type over $\C$, with enough locally free sheaves. The formal Morse lemma identifies each germ with the zero fibre of a nondegenerate quadratic form. The stabilized residue field is a generator on each factor with formal Clifford endomorphism algebra \cite[Sections 4 and 5.4--5.5]{Dyc}. A complex Clifford algebra of even rank is graded Morita equivalent to $\C$. In particular this argument takes place in the split closure and does not require global spinor bundles on the singular fibre. Here the ambient dimension is $4p^2$ and both sides use parity grading. Matching the simple factors by support proves the second equivalence and concludes the proof.\hfill$\square$

\paragraph{Disclosure.} OpenAI ChatGPT developed and audited the arguments and generated the text. Python and SymPy were used for supplementary checks. No human verification is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}